\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{mathpazo,amssymb,mathtools,microtype}
\usepackage[a4paper,textwidth=155mm,textheight=234mm,centering,headheight=15pt,headsep=7mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{154960}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered=true,
 pdftitle={An elementary proof of modularity for an elliptic curve of conductor 11},
 pdfsubject={Modularity, eta products, and representations by quadratic forms}]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\OO}{\mathcal O}
\newcommand{\B}{\mathcal B}
\newcommand{\R}{\mathcal R}
\newcommand{\N}{\mathcal N}
\newcommand{\calD}{\mathcal D}
\newcommand{\ee}{\varepsilon}

\newcommand{\Mat}{\operatorname{Mat}}

\newcommand{\dd}{\mathrm d}

\title[Modularity for an elliptic curve of conductor 11]{An elementary proof of modularity\\ for an elliptic curve of conductor 11}
\subjclass[2020]{Primary 11G05, 11F20\quad Secondary 11E25, 11F27}
\keywords{Elliptic curves, modularity, eta products, theta series, Brandt matrices}
\author[M. Davidson]{Morley Davidson}
\address{Department of Mathematical Sciences, Kent State University, Kent, OH 44242, USA}
\date{28 December 2026}
\hypersetup{pdfauthor={Morley Davidson}}

\makeatletter
\let\manuscriptdate\@date
\let\@date\@empty
\renewcommand{\@setauthors}{%
  \begingroup
  \centering
  {\large\scshape\authors\par}
  \vskip 4pt
  {\small\manuscriptdate\par}
  \endgroup
  \vskip 12pt}
\makeatother
\begin{document}
\begin{abstract}
We give an elementary proof of modularity for the classical elliptic
curve $y^2+y=x^3-x^2$ of conductor 11.
We first identify the coefficient of $q^p$ in
$\eta(\tau)^2\eta(11\tau)^2$ with $p$ minus the number of affine
points over $\F_p$.
For each odd prime $p\ne11$ we assign distinct lines in $\F_p^2$
to the summands in Euler's pentagonal expansion, bounding their
number by $p+1$ before any cancellation of signs.
With this bound, congruences modulo $p$ and modulo five suffice
to prove equality apart from a few direct checks.
We obtain the first congruence from a differential identity proved
by formal theta series, and the second from a logarithmic derivative
and a permutation of the points.
Counting sublattices gives the full Euler product, while a Gaussian
summation and a calculation with twelve cosets show directly how
the eta product transforms.
We prove that it is a normalized newform and illustrate the
point-count argument at conductor 32, where parity supplies
the second congruence.
\end{abstract}
\maketitle

\section{Introduction}\label{intro}

With $E(q)=\prod_{m\ge1}(1-q^m)$, define the integers $a(n)$ by the expansion
\begin{equation}\label{prod}
 F(q)=qE(q)^2 E(q^{11})^2
 =\sum_{n\ge1}a(n)q^n
 =q-2q^2-q^3+2q^4+q^5+2q^6-2q^7+\cdots .
\end{equation}
For $\Im\tau>0$ we write $q=e^{2\pi i\tau}$ and
$f(\tau)=F(q)=\eta(\tau)^2\eta(11\tau)^2$ in Dedekind's notation.
For each prime $p$, including $11$, define the affine count and trace by
\[
 N_p=\#\{(x,y)\in\F_p^2:y^2+y=x^3-x^2\},
 \qquad t_p=p-N_p .
\]
The projective closure $C$ has just one point at infinity, so that
$t_p=p+1-\#C(\F_p)$ with the singular point included at $11$.

\begin{theorem}\label{main}
The elliptic curve $C/\Q$ has conductor $11$ and is modular,
with associated normalized newform $f$ of weight two and trivial
character on $\Gamma_0(11)$.
For every prime $p$ the coefficient of \eqref{prod} satisfies
\begin{equation}\label{claim}
                         a(p)=t_p .
\end{equation}
More generally, for every positive integer $n$ one has
\begin{equation}\label{rec}
 a(pn)=a(p)a(n)-\mathbf 1_{p\ne11}\,p\,a(n/p),
\end{equation}
where a coefficient with nonintegral index is interpreted as zero.
The equality of the two $L$-series includes the Euler factor at $11$ and takes the form
\begin{equation}\label{Eulerprod}
 L(f,s)=\sum_{n\ge1}\frac{a(n)}{n^s}
 =\frac{1}{1-11^{-s}}\prod_{p\ne11}
       \frac{1}{1-t_p p^{-s}+p^{1-2s}} = L(C,s).
\end{equation}
\end{theorem}

We use modularity in its $L$-series formulation, which requires
both the arithmetic identity \eqref{Eulerprod} and the newform
property of the series on the left.
We first prove \eqref{Eulerprod} coefficientwise and then verify
absolute convergence for $\Re s>2$.
We give the local definitions in Section~\ref{arithmetic}
and the modular ones in Section~\ref{modularity}, following the
conventions of Sutherland \cite[Definitions~24.30--24.32]{Sutherland}.

Our contribution concerns the proof of this classical theorem.
Serre \cite[\S2.2.3]{Serre} gives the same example with $y$ replaced
by $-y$ and attributes the formula to Eichler and Shimura.
The relevant theory of congruence zeta functions goes back to
Eichler \cite{Eichler} and Shimura \cite{Shimura61}.
In particular, the explicit application in \cite[p.~209]{Shimura66}
already takes a theorem on the zeta functions of curves uniformized
by modular functions as its starting point.
For this special curve the classical proof thus predates the general
modularity theorem for elliptic curves over $\Q$.

I had been showing Euler's pentagonal number expansion to someone
outside mathematics and explaining the multiplicativity of Ramanujan's
tau function, whose generating series is $qE(q)^{24}$.
I thought of Edward Frenkel's \emph{Love and Math} \cite{Frenkel}
and his wish to share the mysteries of mathematics.
Remembering the example of conductor eleven, I showed them his
Numberphile video on the Langlands program \cite{Numberphile}.
How could the product in \eqref{prod} tell us how many points
lie on a cubic modulo a prime?
As soon as we finished watching, it occurred to me to ask AI
for help in finding elementary proofs of multiplicativity and
\eqref{claim}.

\subsection{Two congruences and a bound}
Let $g$ be a cubic polynomial with integer coefficients and let $p$
be an odd prime.
A single coefficient of $g(X)^{(p-1)/2}$ gives the residue modulo
$p$ of the trace $p-\#\{(X,Y)\in\F_p^2:Y^2=g(X)\}$.
Suppose that the coefficient of $q^p$ in an infinite product has
this same residue.
How much information about the size of this coefficient is needed
to recover an equality of integers?
For the classical example of conductor eleven, we show that counting
the terms in Euler's pentagonal expansion without regard to sign
suffices once one brings a second modulus into the argument.

The elementary estimate $|t_p|\le p$ follows at once by counting
at most two possible ordinates for each abscissa.
For odd primes $p\notin\{5,11\}$ we shall establish three further facts, namely
\begin{equation}\label{three}
 |a(p)|\le p+1,\qquad a(p)\equiv t_p\pmod p,\qquad
 a(p)\equiv t_p\equiv p+1\pmod5 .
\end{equation}
Since $5p$ divides the difference $a(p)-t_p$ and
$|a(p)-t_p|\le 2p+1<5p$, these elementary estimates prove \eqref{claim} without a square-root estimate for either
quantity.

The appearance of $p+1$ in the first inequality has a geometric
explanation that involves only elementary linear algebra.
We use congruence conditions on the indices in the fourfold
pentagonal expansion to assign a distinct line in $\F_p^2$ to each
summand contributing to $a(p)$.
Thus the bound holds before any cancellation of signs, a feature
of the estimate that would be lost by first collecting like powers.

The congruence modulo five has independent explanations on
the two sides of \eqref{claim}.
On the curve we exhibit a permutation with cycles of length five,
while on the product side we obtain the full congruence
\begin{equation}\label{fiveall}
 a(n)\equiv\sum_{\substack{d\mid n\\11\nmid d}}d\pmod5
 \qquad(n\ge1)
\end{equation}
from a single logarithmic derivative.

\subsection{Earlier work and the scope of the proof}
The question of an elementary proof already arises in the literature
on the congruence \eqref{fiveall}.
Chowla \cite[Part~2, pp.~10--15]{Chowla}, reporting joint work
with J.~Cowles, takes the prime congruence as assertion~(A) and
records an unsuccessful attempt to prove it directly by elementary
means.
He deduces the case $(n,11)=1$ from~(A) using the Euler product,
while a modern modular derivation of \eqref{fiveall} appears in
Charlton, Medvedovsky and Moree \cite[\S3.1, (25)]{CMM}.

The relation between the coefficients of an invariant differential
and the local zeta function is also classical.
Honda \cite{Honda} treats this relation through formal groups, and
Sadek \cite[Corollary~2.1(a)]{Sadek} records the congruence modulo
$p$ in a local parameter.
Yamamoto \cite[Proposition~1.2 and Example~2.1(b)]{Yamamoto}
discusses recovery of the trace for $p\ge17$ from its residue
and Hasse's bound, and treats the curve $C$ explicitly.
His identification of the series at conductor eleven uses
Eichler--Shimura for $X_0(11)$ and the isogeny between the two
models.

Granville \cite[\S9.5]{Granville} also discusses counting points
modulo $p$ and recovering the count for large $p$ by Hasse's bound.
In \S16.2 of the same lectures he lists \eqref{prod} with the curve
$y^2+y=x^3-x^2-10x-20$, which is $5$-isogenous to $C$
\cite{LMFDB}.
His treatment of conductor thirty-two is particularly relevant to
the example in Section~\ref{extension}.

Golyshev and van Straten \cite[pp.~244--245]{GvS} come especially
close to the pair of congruences in \eqref{three}.
They discuss the Hasse invariant of the associated truncated period in the
Ap\'ery family, identify $C$ as the fiber at parameter one, and
explain the divisibility of the projective count by five through
rational torsion.
Since their passage from traces to Fourier coefficients invokes
modularity, the question remains how to obtain both congruences on
the product side independently of the point count.

Two other antecedents can be compared by exact changes of variables.
The products that furnish our parameter are equivalent to those
of Yang \cite[\S2.2]{Yang}, as we show in Section~\ref{products}.
The lattices that yield the Euler factors give precisely the two
quaternary forms in Theorem~4 of Langlands \cite{Langlands}.
We make the identification in Section~\ref{lattices} and give an
elementary proof of their theta-series identity.

The identification of the eta product as a newform is also classical.
It is the first entry in the list of Martin and Ono
\cite[Theorem~1]{MartinOno}, and the transformation law is a special
case of Newman's theorem on eta quotients, for which Savitt
\cite{Savitt} gives an elementary proof.
We include a direct verification at this level to keep both
parts of the modularity argument self-contained.

We are unaware of an earlier entirely elementary proof of
\eqref{claim} for the curve of conductor eleven.
What appears to be new is the combination of a bound for the
number of individual pentagonal summands, a formal derivation
of the differential and independent arguments for the two
congruences.
In particular, the proof of \eqref{claim} requires neither a
modularity criterion nor a theorem on zeta functions, and no
estimate for a character sum enters the argument.

Sections~\ref{shell} and~\ref{arithmetic} reduce the prime formula to
a single proposition on power series, which we prove in
Sections~\ref{theta}--\ref{calc} using Jacobi's product and finite
algebra.
Readers interested only in \eqref{claim} may therefore stop at
the end of Section~\ref{calc}.
By counting sublattices in Sections~\ref{lattices} and~\ref{brandt},
we establish the recurrence and give a second proof of both the
bound and the congruence modulo five at prime indices.
Only in Section~\ref{modularity} do we use the complex variable
$\tau$ to prove the transformation law, vanishing at the cusps and
newness.
The argument there uses elementary calculus and convergent power
series, with the required summation formula proved explicitly.
Section~\ref{extension} considers the scope of the point-count
argument for other eta products.

\section{Counting the pentagonal summands}\label{shell}

Both the count in this section and the differential calculation in
Section~\ref{theta} begin with Jacobi's triple product, which we
write for independent variables $Q$ and $z$ in the form
\begin{equation}\label{jac}
 G(z)=G(z;Q)=\sum_{n\in\Z}(-z)^n Q^{n(n-1)/2}
 =E(Q)\prod_{m\ge1}(1-zQ^{m-1})(1-z^{-1}Q^m).
\end{equation}
For completeness, let $E_r=\prod_{j=1}^r(1-Q^j)$ with $E_0=1$
and observe that induction on $M$, multiplying by one additional
factor at each step, gives
\[
 \prod_{j=0}^{M-1}(1+tQ^j)
 =\sum_{r=0}^M t^r Q^{r(r-1)/2}
                   \frac{E_M}{E_r E_{M-r}} .
\]
After setting $M=2L$ and $t=-zQ^{-L}$, divide by
$(-z)^L Q^{-L(L+1)/2}$ and replace the summation index $r$ by $L+n$.
The factors with negative powers of $Q$ on the left then give precisely
the factors $1-z^{-1}Q^j$ for $1\le j\le L$, while the remaining
factors are $1-zQ^{j-1}$.
For fixed $n$ the quotient of the three finite products tends
coefficientwise to $1/E(Q)$, and only finitely many $n$ contribute
to any prescribed degree.
This proves \eqref{jac} and, on setting $Q=q^3$ and $z=q$,
gives Euler's pentagonal identity
\begin{equation}\label{pentEuler}
 E(q)=\sum_{r\in\Z}(-1)^r q^{P(r)},\qquad P(r)=r(3r-1)/2 .
\end{equation}

\begin{samepage}
\begin{proposition}\label{unsigned}
For every odd prime $p\ne11$ the equation
\[
 P(r_1)+P(r_2)+11P(k_1)+11P(k_2)=p-1
\]
has at most $p+1$ ordered solutions in integers.
In particular, the estimate $|a(p)|\le p+1$ holds at these primes.
\end{proposition}
\end{samepage}

\subsection{A norm and a residue condition}
To combine one factor of $E(q)$ with one of $E(q^{11})$, we use
the ring $\OO=\Z[\omega]$ with $\omega=(1+\sqrt{-11})/2$.
Since $\omega^2=\omega-3$, the norm $N(s)=s\bar s$ on this ring
has the useful expression
\[
 12N(a+b\omega)=12(a^2+ab+3b^2)
                =(a-5b)^2+11(a+b)^2 .
\]
Setting $a-5b=6r-1$ and $a+b=6k-1$ gives a bijection
between pairs $(r,k)$ and elements $a+b\omega$ with
$a+b\equiv-1\pmod6$, since $b=k-r$.
Under this bijection the two signs combine to give
$(-1)^{r+k}=(-1)^b$, and the expansion \eqref{pentEuler} becomes
\begin{equation}\label{pent}
 qE(q^2)E(q^{22})
 =\sum_{\substack{a,b\in\Z\\a+b\equiv-1\ (6)}}
                 (-1)^b q^{N(a+b\omega)} .
\end{equation}
Since the square of the left side is $F(q^2)$, we must count ordered pairs $(s,t)$ of norm sum $2p$,
both coordinates satisfying the indicated residue condition.
In particular, both map to $-1$ under the ring homomorphism
$\rho:\OO\to\F_3$ determined by $\rho(\omega)=1$.

We regard each pair as an element of the ring
$\R=\OO+\OO j$ with relations $j^2=-1$ and $js=\bar s j$ for $s\in\OO$.
The multiplication can be read directly from the faithful representation
\begin{equation}\label{quat}
 A=s+tj\longmapsto
 \begin{pmatrix}s&t\\-\bar t&\bar s\end{pmatrix},
 \qquad A^*=\bar s-tj,\qquad
 AA^*=A^*A=\N(A)=N(s)+N(t).
\end{equation}
The adjugate and determinant in this representation give the
involution $A\mapsto A^*$ and the multiplicative norm $\N$.

\begin{lemma}\label{split}
For each prime $p\ne11$ there is an isomorphism
$\R/p\R\simeq\Mat_2(\F_p)$ under which the norm and involution
become determinant and adjugation, respectively.
\end{lemma}
\begin{proof}
The algebra $K=\OO/p\OO$ is a quadratic field or the product
$\F_p\times\F_p$, since $T^2-T+3$ has discriminant $-11$.
In either case we can choose an element $h\in K$ for which $h\bar h=-1$.
In the product we may take $(1,-1)$, while in the field the norm
on units is $z\mapsto z^{p+1}$ and has kernel of size at most $p+1$.
Its image in $\F_p^\times$ therefore has at least $p-1$ elements.

Let $s$ act on the two-dimensional $\F_p$-space $K$ by
multiplication and let $j$ act by $z\mapsto h\bar z$.
Since the actions satisfy the defining relations of $\R$, they give a
homomorphism from $\R/p\R$ into the endomorphism algebra of $K$.
If $sz+th\bar z$ vanishes identically, taking $z=1,\omega$
gives $s=t=0$, since $\omega-\bar\omega$ is a unit in $K$.
This proves injectivity, which suffices because both algebras have
dimension four over $\F_p$.

Passing from the coordinates in the basis $1,\omega$ to
$(z,\bar z)$ uses a matrix of determinant $\bar\omega-\omega$,
which is invertible over $K$.
In the latter coordinates the matrix has rows $(s,th)$ and
$(\bar t\bar h,\bar s)$, so its determinant is $s\bar s+t\bar t$
and its trace is $s+\bar s$.
The adjugate is consequently the image of $(s+\bar s)-A=A^*$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{unsigned}]
Associate to a solution the element $A=s+tj$ obtained from
\eqref{pent}, of norm $2p$.
Its matrix in Lemma~\ref{split} has rank one, because it has
determinant zero and $p^2\nmid2p$.
We assign to $A$ the image line of this matrix in $\F_p^2$.

If $A$ and $B$ have the same image line, the adjugate of the
first matrix kills the image of the second, so $A^*B$ belongs to $p\R$.
It follows that the integral element $U=A^*B/p$ satisfies
\begin{equation}\label{collision}
       \N(U)=4,\qquad AU=2B,\qquad BU^*=2A .
\end{equation}
Write $U=r+tj$ with $r,t\in\OO$ and return to the integral
representation \eqref{quat}.
The first rows of $A$ and $B$ both reduce to $(-1,-1)$ under $\rho$,
so the first row of $AU=2B$ gives
\begin{equation}\label{test3}
                \rho(r-\bar t)=\rho(t+\bar r)=2 .
\end{equation}
From $4N(a+b\omega)=(2a+b)^2+11b^2$ we see that the only
nonzero elements of $\OO$ of norm at most four are
$\pm1,\pm\omega,\pm\bar\omega,\pm2$, of respective norms $1,3,3,4$.
Among the four possibilities $\pm2,\pm2j$ with a zero coordinate,
only $2$ satisfies both conditions in \eqref{test3}.
When $N(r)=1$ and $N(t)=3$, exactly one of $\rho(t),\rho(\bar t)$
vanishes, whereas $\rho(r)=\rho(\bar r)$, making \eqref{test3}
impossible.
When $N(r)=3$ and $N(t)=1$, the same test leaves
$\bar\omega+j$ and $\omega-j$.

The last two possibilities are adjoints of one another, so after
interchanging $A$ and $B$ if necessary we may assume that
$U=\bar\omega+j$.
Modulo two each coordinate of $A$ and $B$ belongs to
$\{1,\omega\}\subset\OO/2\OO=\F_4$, by the parity condition in
\eqref{pent}.
Reducing \eqref{collision} gives $AU=BU^*=0$ modulo two, which shows that
the second coordinate is $\bar\omega$ times the first for $A$,
and $\omega$ times the first for $B$.
Since $\omega\bar\omega=1$ in $\F_4$, the only possible residue
pairs are $(\omega,1)$ and $(1,\omega)$, respectively.

Now write $A=(a+b\omega)+(c+d\omega)j$, where $a,d$ are even
and $b,c$ are odd.
The coefficient of $\omega$ in the first coordinate of $AU$ is
$-a-d$, which is divisible by four because $AU=2B$ and the
first coordinate of $B$ reduces to one.
On the other hand, the same parities give
\[
  2p=\N(A)=a^2+ab+3b^2+c^2+cd+3d^2
                  \equiv a+d\equiv0\pmod4 .
\]
Since $p$ is odd, this contradiction leaves only $U=2$, in
which case \eqref{collision} forces $A=B$.
There are exactly $p+1$ lines in $\F_p^2$, which proves the assertion.
\end{proof}

\section{From a differential identity to an integer equality}\label{arithmetic}

For the remainder of the paper let $D=q\,\dd/\dd q$ and let
$D\log f$ denote $(Df)/f$ for any nonzero formal Laurent series.
We first give a change-of-variable lemma that will also apply
to the example in Section~\ref{extension}.

\begin{lemma}\label{transfer}
Suppose that $p$ is odd, $g\in\Z[X]$ has constant term one,
and $x=cq+O(q^2)$ has $p$-integral rational coefficients with
$c$ a unit modulo $p$.
Choosing the square root with constant term one, we have
\begin{equation}\label{transferid}
 [q^p]\,\frac{Dx}{c\sqrt{g(x)}}
     \equiv [X^{p-1}]\,g(X)^{(p-1)/2}\pmod p .
\end{equation}
For any polynomial $f\in\Z[X]$ of degree at most three, the trace
$p-\#\{(X,Y)\in\F_p^2:Y^2=f(X)\}$ is congruent modulo $p$ to
$[X^{p-1}]f(X)^{(p-1)/2}$.
\end{lemma}
\begin{proof}
Set $m=(p-1)/2$ and consider the series $L(X)=g(X)^{-1/2}$
over the rationals before reducing modulo $p$.
The expansion of $(1-T)^{-1/2}$ has coefficients
$4^{-j}\binom{2j}{j}$, so all coefficients of $L$ are $p$-integral.
In characteristic $p$ the identity $L=g^m L^p$ gives
$L\equiv g^m$ through degree $p-1$, since $L^p=1+O(X^p)$.

For $0\le k<p-1$ the coefficient of $q^{p-1}$ in $x^k x'$
vanishes modulo $p$, as is seen by differentiating
$x^{k+1}/(k+1)$.
The same coefficient is $c^p$ at $k=p-1$ and zero at every
larger $k$, so division by $c$ and Fermat's little theorem
give \eqref{transferid}.

To obtain the second assertion, write $\chi$ for the quadratic
character on $\F_p$, extended by $\chi(0)=0$.
There are $1+\chi(f(X))$ ordinates for each $X$, so the trace
is $-\sum_X\chi(f(X))$, which by Euler's criterion is congruent
to $-\sum_X f(X)^m$.
Among the powers of degree less than $2(p-1)$ only $X^{p-1}$ has
nonzero sum in $\F_p$, and that sum is $-1$.
Indeed, the constant sums to zero, and for any other exponent
$k\ne p-1$ we can choose $\lambda\in\F_p^\times$ with $\lambda^k\ne1$
by reducing $k$ modulo $p-1$ and using the polynomial root bound.
Multiplying the variable by $\lambda$ leaves the sum unchanged and
multiplies it by $\lambda^k$, so it vanishes.
The claimed coefficient formula now follows from the degree
bound $\deg f^m<2(p-1)$.
\end{proof}

\subsection{The four products at level eleven}
We group the factors away from eleven in pairs of opposite residue
classes and, for $1\le i\le5$ and $e\in\Z^5$, write
\[
 P_i=\prod_{\substack{m\ge1\\m\equiv\pm i\ (11)}}(1-q^m),
 \qquad P^e=\prod_{i=1}^5 P_i^{e_i}.
\]
To make the coefficient transfer work for $F$, we will need a
parameter that expresses both the equation of the cubic and its
differential in terms of these products.

\begin{samepage}
\begin{proposition}\label{param}
Define four series in $\Z[[q]]$ by the formulas
\begin{equation}\label{coords}
 \begin{aligned}
 x&=qP^{(1,1,-2,1,-1)},& u&=P^{(1,-1,-2,2,0)},\\
 v&=q^2P^{(3,0,-3,1,-1)},& w&=qP^{(2,-1,-2,3,-2)} .
 \end{aligned}
\end{equation}
These series satisfy the three algebraic identities
\begin{equation}\label{algebraic}
 u=1-x,\qquad w=x-v,\qquad v(1-v)=x^2(1-x)
\end{equation}
and the following identity of formal differentials,
\begin{equation}\label{diff}
                       \frac{Dx}{1-2v}=F(q).
\end{equation}
\end{proposition}
\end{samepage}

One way to discover the four products is to start with $x(0)=v(0)=0$
and solve $Dx=(1-2v)F$, $Dv=x(2-3x)F$ recursively over $\Q$.
Since $F$ has zero constant term, the coefficients of degree $n$
on the right involve only coefficients of $x,v$ of smaller degree.
For each of $x,1-x,v,x-v$, remove its initial power of $q$ and
successively divide out factors $(1-q^n)^{e_n}$, choosing $e_n$
to cancel the coefficient of degree $n$.
The exponents suggest the periodic pattern in \eqref{coords}, which
Sections~\ref{theta}--\ref{calc} establish independently of any
series truncation.

We first give the arithmetic argument assuming Proposition~\ref{param}.
Observe that $(x,-v)$ is a point on $C$ approaching $(0,0)$,
with $x=q+O(q^2)$ and $v=q^2+O(q^3)$.
The constant terms therefore specify the sign in
\[
 1-2v=\sqrt{g(x)},\qquad g(X)=1-4X^2+4X^3 .
\]
For odd $p$, completing the square on $C$ gives
$(2Y+1)^2=g(X)$, without changing the affine count.
Both parts of Lemma~\ref{transfer} now apply to the same polynomial
and yield
\begin{equation}\label{modp}
              a(p)\equiv [X^{p-1}]g(X)^{(p-1)/2}
                         \equiv t_p\pmod p .
\end{equation}

\subsection{The coefficient congruence modulo five}
The divisor sum in \eqref{fiveall} occurs in the negative logarithmic
derivative of $\prod_{i=1}^5 P_i$.
We therefore seek a monomial in the four products whose exponents
at all five residue pairs are congruent to one modulo five and
whose logarithmic derivative is congruent to $-F$.
The exponent vectors in \eqref{coords} suggest the choice
\[
        h=\frac{v^2w}{u^2}=q^5P^{(6,1,-4,1,-4)} .
\]
Differentiating the cubic in \eqref{algebraic} and using
\eqref{diff} gives $Dv=x(2-3x)F$.
The logarithmic derivative of $h$ can consequently be evaluated as
\begin{equation}\label{hder}
 \begin{aligned}
 \frac{D\log h}{F}
 &=\frac{2x(2-3x)}v+
    \frac{1-2v-x(2-3x)}{x-v}+\frac{2(1-2v)}{1-x}\\
 &=\frac{5(1-v)}x-1 .
 \end{aligned}
\end{equation}
For the second equality, multiply through by $xv(x-v)(1-x)$
and replace each occurrence of $v^2$ by $v-x^2(1-x)$.
Since $F/x$ is an integral unit, the right side of \eqref{hder}
after multiplication by $F$ reduces to $-F$ modulo five.
In the product for $h$ the initial power $q^5$ contributes the
constant five to $D\log h$, which also disappears on reduction.
The remaining factors thus yield the coefficientwise congruence
\begin{equation}\label{five}
 F\equiv-D\log h\equiv
 \sum_{\substack{d\ge1\\11\nmid d}}\frac{d q^d}{1-q^d}\pmod5 .
\end{equation}
This proves \eqref{fiveall} directly and in particular gives
$a(p)\equiv p+1\pmod5$ for $p\ne11$.

\subsection{The point count modulo five}
Although rational five-torsion explains the corresponding
divisibility of $\#C(\F_p)$, one can see the five-element orbits
directly by writing the classical Lyness recurrence \cite{Dolan}
in coordinates with both signs reversed.

\begin{lemma}\label{fivecurve}
For every prime $p\ne11$, the projective count $N_p+1$
is divisible by five.
\end{lemma}
\begin{proof}
After removing the point at infinity and the four points with
$X=0,1$, we write $V=-Y$ and introduce the two coordinates
\[
        a=\frac1{1-X},\qquad b=\frac{X^2}{X^2-V}.
\]
The cubic forces $X=0$ or $1$ if $V=X^2$ or $V=0$,
so both coordinates are defined and avoid zero and one.
To see exactly which pairs arise, substitute the inverse formulas
$X=1-1/a$, $V=X^2(1-1/b)$ into the cubic and obtain
\[
 V(1-V)-X^2(1-X)=\frac{(a-1)^2}{a^4b^2}\,G_0(a,b),
 \qquad G_0(a,b)=(a-1)(b-1)(a+b-1)-ab .
\]
Thus the remaining points correspond bijectively to the zeros of
$G_0$ with $a,b\notin\{0,1\}$.

The transformation $T(a,b)=(b,(1-b)/a)$ preserves this set,
because $a+b\ne1$ there and
$G_0(T(a,b))=(1-b)G_0(a,b)/a^2$.
The successive overlapping pairs in its orbit are supplied by
\[
 a,\quad b,\quad \frac{1-b}{a},\quad
 \frac{a+b-1}{ab},\quad\frac{1-a}{b},\quad a,\quad b .
\]
It remains to rule out fixed points, since the displayed sequence
shows that every orbit has length dividing five.
At a fixed point $a=b$ and $a^2=1-a$, whence $G_0=0$ gives
$a^2(2a-1)=1$.
Substituting $a^2=1-a$ once more yields $5a=4$, and squaring this last relation gives
$16=25(1-a)=5$ in $\F_p$.
This can happen only in characteristic eleven, and restoring the
five removed points proves the lemma.
\end{proof}

\subsection{Deduction of the prime formula}
Proposition~\ref{unsigned}, \eqref{modp}, \eqref{five} and
Lemma~\ref{fivecurve} establish \eqref{three} whenever $p$ is odd
and $p\notin\{5,11\}$.
In particular, the divisibility by $5p$ proves equality for $p=3$
as well as for all larger primes in this range.
For the remaining primes direct multiplication and enumeration give
\[
 \begin{array}{c|rrr}
 p&2&5&11\\ \hline
 a(p)&-2&1&1\\
 N_p&4&4&10
 \end{array}
 \qquad
 \begin{array}{c|rrrrrrrrrrr}
 X\bmod11&0&1&2&3&4&5&6&7&8&9&10\\ \hline
 \#\{Y\}&2&2&0&0&0&2&0&1&1&0&2
 \end{array},
\]
where the last row displays the individual fibers at the bad prime.
In odd characteristic the polynomial $g$ has a repeated root only
at $p=11$, since $g'(X)=4X(3X-2)$, $g(0)=1$ and
$g(2/3)=11/27$ when $p\ne3$.
The tangents at the node are $2Y+1=\pm2(X-2/3)$, so the two
branches are both rational.
The affine equation is smooth at two because its $Y$-derivative
is one, and the point at infinity $[0:1:0]$ is smooth in every
characteristic because the derivative with respect to the homogenizing
variable is one there.

\subsection{Minimality and the local factors}
We spell out the local conventions to identify the conductor and
the Euler factor at eleven without an appeal to a table of curves.
For an integral Weierstrass equation
\[
 Y^2+(a_1X+a_3)Y=X^3+a_2X^2+a_4X+a_6
\]
let $P(X)$ be the monic cubic on the right after completing the
square on the left.
To see that the Weierstrass discriminant
$\Delta=16\operatorname{disc}(P)$ is integral even at two,
write $P=X^3+b_2X^2/4+b_4X/2+b_6/4$, where
$b_2=4a_2+a_1^2$, $b_4=2a_4+a_1a_3$ and $b_6=4a_6+a_3^2$.
Expansion of the cubic discriminant gives
\[
 \Delta=-b_2^2(b_2 b_6-b_4^2)/4-8b_4^3-27b_6^2+9b_2b_4b_6,
\]
where $b_2 b_6-b_4^2$ is divisible by four.

An integral equation is minimal at $p$ if no Weierstrass change
$X=u^2X'+r$, $Y=u^3Y'+sX'+t$, with $u\ne0$, lowers the
$p$-adic valuation of $\Delta$ while keeping the coefficients
integral at $p$.
After completion of the square the new cubic is
$u^{-6}P(u^2X'+r)$, so each root difference is divided by $u^2$
and the discriminant by $u^{12}$.
For our equation $P=X^3-X^2+1/4$ gives $\Delta=-11$, and hence
every valuation is already zero or one.
No nonnegative valuation can therefore be lowered by the required
positive multiple of twelve.

A curve with only smooth or nodal reductions in minimal equations
is semistable, and its conductor is the product of the primes of
nodal reduction.
Thus $C$ is semistable with conductor $11$ by the calculation above.
For such a curve the Hasse--Weil $L$-series is defined by multiplying
the reciprocals of the local polynomials evaluated at $T=p^{-s}$.
The polynomial is $1-t_pT+pT^2$ at a smooth prime and $1-T$ at
a split node, the only cases that occur here.
Our count $t_{11}=1$ includes the node itself and agrees with
the linear factor in \eqref{Eulerprod}.

\section{Two addition formulas for formal theta series}\label{theta}

To prove Proposition~\ref{param}, we seek a single series whose
differences of values factor into the products $P_i$ and whose
derivatives can also be expressed in terms of those products.
The two identities we need are formal versions of the addition
formulas for the Weierstrass functions \cite[\S23.10(i)]{DLMF}.
We derive them from \eqref{jac} to keep the argument independent
of the theory of elliptic functions.

With $G(z)=G(z;Q)$ as in \eqref{jac}, let $\delta=z\partial_z$,
where $\partial_z$ holds $Q$ fixed, and put
\begin{equation}\label{defineZH}
 \begin{aligned}
 S&=\sum_{n\ge1}\frac{nQ^n}{1-Q^n},& c&=\frac1{12}-2S,\\
 Z(z)&=\frac{\delta G(z)}{G(z)}-\frac12,&
 H(z)&=-\delta Z(z)+c .
 \end{aligned}
\end{equation}
Shifting or reversing the summation index in \eqref{jac} gives
$G(Qz)=G(1/z)=-z^{-1}G(z)$, from which logarithmic differentiation
yields the transformation rules
\begin{equation}\label{shifts}
 Z(Qz)=Z(z)-1,\quad Z(1/z)=-Z(z),\quad
 H(Qz)=H(1/z)=H(z).
\end{equation}
At $z=1$ the choice of $c$ gives the local expansions
\begin{equation}\label{local}
       Z(e^t)=t^{-1}+ct+O(t^3),\qquad H(e^t)=t^{-2}+O(t^2).
\end{equation}
In the logarithmic derivative of \eqref{jac} the factor $1-e^t$
contributes $1/t+1/2+t/12+O(t^3)$.
The remaining paired factors have odd logarithmic derivative with
linear coefficient $-2\sum_{n\ge1} Q^n/(1-Q^n)^2=-2S$, where the
equality follows by interchanging the two summation indices after
geometric expansion.
In particular, the constant term in the expansion of $H(e^t)$
vanishes, a fact that will determine the constant in the second
addition formula.

\begin{lemma}\label{adds}
In the ring of formal power series in $Q$ with Laurent polynomial
coefficients in the independent variables $z,b$, we have, after clearing
denominators, the two identities
\begin{align}
 H(z)-H(b)&=-\frac{b E(Q)^6 G(zb)G(z/b)}{G(z)^2G(b)^2},
       \label{add}\\
 \big(Z(zb)-Z(z)-Z(b)\big)^2&=H(zb)+H(z)+H(b).
       \label{square}
\end{align}
\end{lemma}

\begin{proof}
Suppose $f(z)=\sum_k f_k z^k\in\Q(b)[z,z^{-1}][[Q]]$ admits
the coefficientwise substitution $z\mapsto Qz$ and satisfies
\[
 f(Qz)=\beta z^{-d}f(z),\qquad \beta\in\Q(b)^\times,\quad d\ge1 .
\]
If $f\ne0$, its first nonzero coefficient in $Q$ is a polynomial
in $z$ of degree at most $d$.
Indeed, the relation $\beta f_{k+d}=Q^k f_k$ excludes a negative
index $k$ from that coefficient, since it would yield a term of
lower order in $f_{k+d}$.
Conversely, if a term of index $k+d$ with $k>0$ occurred in the
leading coefficient, then $f_k$ would have strictly smaller order.

To justify the formal substitutions below, observe that
\[
        G^2H=(\delta G)^2-G\delta^2G+cG^2.
\]
After the indicated denominators are cleared, each expression is a
finite sum of products of theta series and their derivatives, with
scalars in $\Q[[Q]]$.
Each summation index $n$ contributes $n(n-1)/2$ to the degree in
$Q$, and replacing $z$ by $Qz$ adds only a linear term in those
indices.
Thus the degrees remain bounded below, with finitely many
contributions at each degree.
The same argument permits the specializations $Q=q^N$, $z=\pm q^i$
and $b=\pm q^j$ used below, for positive $N$ and fixed integers $i,j$.

Multiply the difference between the two sides of \eqref{add}
by $G(z)^2G(b)^2$.
The resulting expression satisfies the transformation rule with
$d=2$ and $\beta=1$, and vanishes at $z=b,b^{-1}$ by
\eqref{shifts} and $G(1)=0$.
At $z=1$ the first side after multiplication equals
$E(Q)^6G(b)^2$, because $\delta G(1)=-E(Q)^3$ by the product,
while the second has the same value by $G(1/b)=-b^{-1}G(b)$.
Since $b$ is indeterminate, a nonzero leading polynomial would have
three distinct roots although its degree is at most two.

For \eqref{square} we multiply the difference by
$G(z)^2G(zb)^2G(b)^2$, giving $d=4$ and $\beta=b^{-2}$.
Before multiplication, the expression inside the square at $z=e^t$
is
\[
       -t^{-1}+\big(\delta Z(b)-c\big)t+O(t^2)
       =-t^{-1}-H(b)t+O(t^2).
\]
The square and the right side of \eqref{square} therefore agree
through the constant term by \eqref{local}.
Their difference has order at least one in $t$, which becomes at
least three after the factor $G(e^t)^2$ is included.
The original difference is invariant under $z\mapsto1/(bz)$ by
\eqref{shifts}, so the cleared difference has another zero of
multiplicity at least three at $z=1/b$.
These multiplicities hold coefficientwise in $Q$ and exceed the
degree bound of four in total, proving the second identity.
\end{proof}

For the differential calculation we need three further identities.
Differentiating \eqref{jac} term by term and comparing the coefficients
of $z^n$ gives the heat identity
\begin{equation}\label{heat}
             2Q\partial_Q G=(\delta^2-\delta)G.
\end{equation}
Differentiating \eqref{add} with respect to $z$ by $\delta$ and
setting $z=b$ leaves only the derivative of $G(z/b)$ in the
numerator, while logarithmic differentiation at independent $z,b$
gives a second useful formula.
In view of $\delta G(1)=-E(Q)^3$, the two results are
\begin{align}
  (\delta H)(b)&=b E(Q)^9G(b^2)/G(b)^4,\label{diagonal}\\
  \frac{\delta H(z)}{H(z)-H(b)}&=Z(zb)+Z(z/b)-2Z(z).\label{second}
\end{align}

When $Q=q^N$ and $z=\pm q^i$, differentiating with respect to $q$
changes both arguments of the theta series.
Writing $L=\delta G(z)/G(z)$, with the substitution made after
differentiation, we obtain from the chain rule and the heat
identity \eqref{heat}
\begin{equation}\label{moving}
 \begin{aligned}
 D\log G(z;Q)
 &=iL+\frac N2\big(c-H(z)+L^2-L\big)\\
 &=\frac N2\left(\left(Z(z)+\frac{i}{N}\right)^2-H(z)
                  +c-\left(\frac{i}{N}-\frac12\right)^2\right).
 \end{aligned}
\end{equation}
Here and below we divide only by series whose leading terms are
nonzero, working in a Laurent series field of characteristic zero.

\section{Product coordinates on the cubic}\label{products}

Throughout this section and the next we specialize to $Q=q^{11}$
and, for each integer $i$ prime to eleven, put
\[
  H_i=H(q^i),\qquad H'_i=(\delta H)(q^i),\qquad
  Z_i=Z(q^i)+i/11 .
\]
By \eqref{shifts}, the sequences $H_i$ and $Z_i$ are periodic
modulo eleven, the former even and the latter odd.
The correction $i/11$ both gives this periodicity and completes
the square in \eqref{moving}.

\subsection{Recovering the equation}
For $1\le i\le5$ we have $G(q^i)=E(Q)P_i$, and we extend the
notation by $P_{11-i}=P_i$.
Substituting in \eqref{add} and \eqref{diagonal} gives the product formulas
\begin{equation}\label{basis}
 \begin{aligned}
 H_j-H_i&=q^j E(Q)^4\frac{P_{i+j}P_{i-j}}{P_i^2P_j^2}
                                      &&(1\le j<i\le5),\\
 H'_i&=q^i E(Q)^6\frac{P_{2i}}{P_i^4} &&(1\le i\le5).
 \end{aligned}
\end{equation}
In particular, the ten differences in the first line are all nonzero.
Dividing them by $B=H_1-H_2=q E(Q)^4P_3/(P_1P_2^2)$ removes
the common factor $E(Q)^4$ and gives a convenient scale for the
remaining computations.

With $i$ indexing the rows and $j$ the columns, the four monomials
in \eqref{coords} give the triangular array
\begin{equation}\label{tri}
\renewcommand{\arraystretch}{1.35}
 \begin{array}{c|cccc}
 (H_j-H_i)/B&j=1&2&3&4\\\hline
 i=2&1&&&\\
 3&x^3u/(vw)&uv/w&&\\
 4&x/w&v/w&xv/w&\\
 5&x^2/v&w/u&x^2/u&xv/u^2
 \end{array}.
\end{equation}
The entries require only a comparison of exponents in \eqref{basis}
and \eqref{coords}, so no relations among $x,u,v,w$ have been
assumed.
For instance, in the first entry of row four, $P_{4-1}$ cancels
the factor $P_3$ in $B$, leaving $P_2^2P_5/(P_1P_4^2)=x/w$.
Subtracting the second entry in that row from the first gives
$(x-v)/w=1$, and subtracting the third from the second gives
$v(1-x)/w=uv/w$ by row three.
Having obtained $w=x-v$ and $u=1-x$, we subtract the second entry
of row five from the first and clear denominators to obtain
\[
           x^2u=v(u+w)=v(1-v).
\]
This proves the algebraic part of Proposition~\ref{param}.

\subsection{Normalization and comparison with Yang's coordinates}
To apply the heat identity to these monomials, we absorb a power
of $q$ into each factor and write $T^r=\prod_i T_i^{r_i}$ for
$r\in\Z^5$, where
\[
             T_i=q^{i(i-11)/22+11/12}P_i \qquad(1\le i\le5).
\]
For the moment we work in $\Q((q^{1/132}))$ to accommodate the
fractional exponents.
On substituting $N=11$ into \eqref{moving} we can use
$D\log E(Q)=-11S$ and $c=1/12-2S$ to cancel the terms involving
$S$, obtaining
\begin{equation}\label{Dlog}
                   D\log T_i=\frac{11}2\,(Z_i^2-H_i).
\end{equation}
The exponent of $q$ in $T_i$ has been chosen to cancel exactly
the constant left after completing the square.
In particular, the two products whose logarithmic derivatives we
shall need take the form
\begin{equation}\label{XM}
 \begin{aligned}
     x&=T^e, & e&=(1,1,-2,1,-1),\\
     F/B&=T^m, & m&=(3,4,1,2,2).
 \end{aligned}
\end{equation}
For the second line, the factorization $E(q)=E(Q)\prod_iP_i$
gives $F/B=P_1^3P_2^4P_3P_4^2P_5^2$, and the additional powers
of $q$ sum to zero in $T^m$.

The products $T_i$ are the generalized eta functions denoted by
$E_i$ in Yang \cite[Proposition~2 and \S2.2]{Yang}.
For comparison with his equation for $X_1(11)$, put
$R_j=E_{4j}/E_{2j}$ in his notation, using $R_j$ in place of
his $W_j$.
Reducing the subscripts by the rules $E_{i+11}=-E_i$ and
$E_{11-i}=E_i$ gives the four quotients
\[
 (R_1,R_2,R_4,R_5)=(T_4/T_2,T_3/T_4,-T_5/T_3,-T_2/T_1).
\]
Consequently Yang's two functions may be written in our coordinates as
\begin{align*}
 X&=-R_1^3R_2^2R_4R_5^2=T^{(-2,-1,1,1,1)}=u/v,\\
 Y&=R_1^4R_2R_4R_5^3=T^{(-3,-1,0,3,1)}=xX^2.
\end{align*}
Conversely, we recover the two original coordinates from
$x=Y/X^2$ and $v=(1-x)/X$.
Upon simplifying the equation and its differential by \eqref{algebraic},
we find
\[
          Y^2-Y=X^3-X^2,\qquad
          \frac{\dd X}{1-2Y}=\frac{\dd x}{1-2v}.
\]
In particular, the change of coordinates preserves the differential
with the indicated choice of sign.
Yang derives the equation by comparing poles of modular functions,
whereas our remaining task is to identify the differential with
$F(q)\,\dd q/q$ using the formal identities of Section~\ref{theta}.

\section{Identification of the differential}\label{calc}

The algebraic identities alone allow any change of parameter
$q\mapsto q+O(q^2)$, so they cannot determine the differential in
\eqref{diff}.
To remove this freedom we compute the logarithmic derivatives of
both products in \eqref{XM} on the cubic.
The first computation expresses $Dx/(1-2v)$ as $B$ times a rational
function of $x,v$, and the second identifies that rational function
with $F/B$ by comparing logarithmic derivatives and constant terms.

\subsection{A linear system for the logarithmic derivatives}
Use $B$ to normalize the differences and $H'_2$ to normalize
the derivatives by setting
\[
 L_i=\frac{H_1-H_i}{B},\qquad J=\frac{H'_2}{B},\qquad
 d=\frac{J^2}{B}=\frac{uv}{x}.
\]
The formula for $d$ follows by comparing the exponents in
\eqref{basis}, and the first column of \eqref{tri} reduces by
$v^2=v-x^2u$ to
\begin{equation}\label{Li}
 (L_1,\ldots,L_5)=
 \left(0,1,\frac{1-x^2-v}{u},\frac{u-v}{u^2},\frac{1-v}{u}\right).
\end{equation}
Similarly, dividing the second line of \eqref{basis} by its value
at $i=2$ gives the five ratios
\begin{equation}\label{ratios}
 \left(\frac{H'_i}{H'_2}\right)_{i=1}^5=
 \left(\frac{x^4}{v^2w},1,\frac{x^3u}{w^2},
       \frac{xv}{u^2w},\frac{x^2w}{u^3}\right).
\end{equation}

To clear the denominators in the next system, set $k=22xu^2$ and
$W_i=kZ_i/J$.
The linear correction in the definition of $Z_i$ cancels in
second differences, so \eqref{second} with $z=q^i$ and $b=q^j$
becomes
\begin{equation}\label{secondsystem}
 W_{i+j}+W_{i-j}-2W_i
       =k\frac{H'_i/H'_2}{L_j-L_i}
       \qquad(i\not\equiv\pm j\pmod{11}).
\end{equation}
Here $1\le i,j\le5$, and the indices on the left are interpreted
by the oddness and periodicity of $W_i$.

For $(i,j)=(2,1),(3,1),(4,1),(5,1),(1,2)$ in that order,
substitution of \eqref{Li} and \eqref{ratios} into
\eqref{secondsystem} gives
\begin{equation}\label{matrix}
 \begin{pmatrix}
 1&-2&1&0&0\\0&1&-2&1&0\\0&0&1&-2&1\\
 0&0&0&1&-3\\-3&0&1&0&0
 \end{pmatrix}
 \begin{pmatrix}W_1\\W_2\\W_3\\W_4\\W_5\end{pmatrix}
 =22\begin{pmatrix}
 -xu^2\\ x(v+x^2-x)\\ -xv\\ x(v-x^2)\\1+x-x^2-(x+1)v
 \end{pmatrix}.
\end{equation}
For instance, the second right-hand entry before reduction is
$-22xu^2 v/w$, by the first column of \eqref{tri}.
To obtain the stated entry, multiply the proposed equality by
$w=x-v$ and cancel $22x$, leaving the relation $v^2=v-x^2u$.
The coefficient matrix has determinant $-22$, so the solution is unique.

We record this solution by giving the coefficients of the five
polynomials $W_i$ in the monomials listed across the top of the array
\begin{equation}\label{Wtable}
 \begin{array}{c|rrrrrr}
 i&1&x&x^2&x^3&v&xv\\\hline
 1&-9&-4& 9&-3&9& 3\\
 2&-7&14&-15&5&7&-5\\
 3&-5&10& 5&-9&5&-13\\
 4&-3&6&3&-1&3&1\\
 5&-1&2&1&7&1&-7
 \end{array}.
\end{equation}
One can verify all six columns at once by multiplying this table,
with the index column omitted, by the matrix in \eqref{matrix}.

\subsection{Two identities in the coordinate ring}
Equation \eqref{Dlog} involves the individual $H_i$, whereas the
table of products gives their differences.
To recover the missing common term, put $K=W_3-W_1-W_2$
and specialize \eqref{square} at $z=q$, $b=q^2$.
Upon replacing $H_i/B$ by $H_1/B-L_i$ and $J^2/B$ by $d$,
we obtain the missing term from the equation
\[
                   3H_1/B=dK^2/k^2+1+L_3 .
\]
For either exponent vector $r=e,m$ in \eqref{XM}, set $s_r=\sum_i r_i$
and introduce the two expressions
\[
 A_r=\sum_i r_iW_i^2-\frac{s_r}{3}K^2,\qquad
 C_r=\sum_i r_iL_i-\frac{s_r}{3}(1+L_3).
\]
Substituting for $H_1/B$ in \eqref{Dlog} then gives the identity
\begin{equation}\label{lambda}
 \Lambda_r:=\frac{D\log T^r}{B}
 =\frac{11}2\left(\frac{d A_r}{k^2}+C_r\right)
 =\frac{vA_r+484x^3u^3 C_r}{88x^3u^3}.
\end{equation}

The differentiation along the cubic that we shall need is given by
\[
 \calD=(1-2v)\partial_x+x(2-3x)\partial_v .
\]
Indeed, $\calD$ annihilates $v(1-v)-x^2(1-x)$, and in taking
derivatives we always substitute $u=1-x$ and $w=x-v$ first.
We will show that both logarithmic derivatives are determined by
a single rational function, namely
\begin{equation}\label{cand}
             U=\frac{(3x-2)v-x^3+5x^2-5x+1}{u^2}.
\end{equation}
More precisely, the two identities to be proved are
\begin{equation}\label{answer}
                  x\Lambda_e=(1-2v)U,\qquad
                  \Lambda_m=\calD U .
\end{equation}

For clarity, we give the polynomial reductions in a form that
also shows how to find $U$ from the first identity.
Representing $a(x)+b(x)v$ by the pair $(a,b)$, we implement the
relation $v^2=v-x^2u$ by the multiplication rule
\[
             (a,b)(c,d)=(ac-x^2u bd,\ ad+bc+bd).
\]
In the numerator of \eqref{lambda} use the entries of
\eqref{Wtable} for $W_i$ and the polynomial vector
\[
   (u^2L_i)_{i=1}^5=(0,u^2,u(1-x^2-v),u-v,u(1-v))
\]
for the term involving $C_r$.
Since $s_e=0$ and $s_m=12$, the two reduced numerators, divided
respectively by $88x^2u$ and $88x^3$, are
\begin{align}
 u^2 x\Lambda_e
 &=1-5x+x^2+9x^3-6x^4+(7x-10x^2+2x^3)v,\label{red1}\\
 u^3\Lambda_m
 &=-3+x+11x^2-12x^3+3x^4+(7-13x+6x^2-2x^3)v.\label{red2}
\end{align}
Multiplying \eqref{red1} by $1-2v$ and dividing by
$(1-2v)^2=1-4x^2u$ yields the numerator $P=u^2U$ in
\eqref{cand}.
For the second identity, direct differentiation gives
\[
 \calD P=(1-2v)(3v-3x^2+10x-5)+x(2-3x)(3x-2),
\]
and $u\calD P+2(1-2v)P$ reduces by the same multiplication rule
to the right side of \eqref{red2}.
Since this last expression is $u^3\calD U$, the reduction
establishes the second equality of \eqref{answer} as well.

\begin{proof}[Conclusion of the proof of Proposition~\ref{param}]
By the definition of $\Lambda_e$, the first equality in
\eqref{answer} says that $Dx=B(1-2v)U$.
Differentiating the cubic in \eqref{algebraic} now gives
$Dv=Bx(2-3x)U$, so the chain rule takes the form $D=BU\calD$
on rational functions evaluated along our series.
Since $U$ has constant term one, the second identity in
\eqref{answer} yields
\[
             D\log U=B\calD U=B\Lambda_m=D\log(F/B).
\]
The quotient of the two units has derivative zero in characteristic
zero and has constant term one, whence $U=F/B$.
Substituting this value of $U$ into the formula for $Dx$
proves the differential identity \eqref{diff}.
\end{proof}

All divisions used to identify the differential have taken place
in characteristic zero.
The identity passed to the arithmetic argument is
$Dx=(1-2v)F$ in $\Z[[q]]$, so none of the denominators in
\eqref{matrix}--\eqref{lambda} imposes an additional restriction on
the counting prime.
This completes the proof of the prime formula \eqref{claim}.

One consequence is the classical interpretation of Ramanujan's
$\tau(p)$ modulo eleven discussed by Mazur \cite[pp.~4--5]{Mazur}.
Indeed, applying the binomial theorem to each factor of $E(q)$ gives
$E(q)^{11}\equiv E(q^{11})\pmod{11}$, whence
\[
 \sum_{n\ge1}\tau(n)q^n=qE(q)^{24}\equiv F(q)\pmod{11},
 \qquad \tau(p)\equiv p-N_p\pmod{11}.
\]
The last congruence includes $p=11$ with the convention on the
singular point made in the introduction.

\section{Two quaternary forms and their lattices}\label{lattices}

The pentagonal expansion also gives access to the coefficients at
composite indices, provided that we take account of the signs.
In Proposition~\ref{unsigned} we kept the individual terms of
\eqref{pent} separate, whereas here we combine them into a
difference of two ordinary representation numbers.

\subsection{Removing the condition modulo three}
For $s=a+b\omega$ we define a weight
$\ee(s)=(a\bmod2)-(b\bmod2)$ by taking both residues in $\{0,1\}$.
The values $0,1,-1,0$ on the classes $0,1,\omega,\bar\omega$
modulo two, respectively, allow us to replace \eqref{pent} by
the unrestricted sum
\begin{equation}\label{single}
            \sum_{s\in\OO}\ee(s)q^{N(s)}=2q E(q^2)E(q^{22}).
\end{equation}
To see the cancellation when $3\mid a+b$, write
$s=\bar\omega z$ with $z\in\OO$, which is possible since
$\bar\omega(c+d\omega)=(c+3d)-c\omega$.
The involution $\bar\omega z\mapsto\bar\omega\bar z$ preserves the
norm and sends $s$ modulo two to $\omega\bar s$, thereby reversing
$\ee$.
Among the remaining elements only those with $a+b\equiv\pm1\pmod6$
can contribute, and on both classes $\ee(s)=(-1)^b$.
Negation identifies the two sums, proving \eqref{single} by
\eqref{pent}.

For each $\lambda\in\{1,\omega,\bar\omega\}$ introduce a sublattice
of the ring \eqref{quat} by setting
\[
 I_\lambda=\{s+tj\in\R:t\equiv\lambda\bar s\pmod{2\OO}\},
 \qquad M_1=\R,\qquad M_2=I_\omega .
\]
All three sublattices have index four and are stable under right
multiplication by $\R$.
Indeed, multiplication by $z\in\OO$ sends the pair $(s,t)$ to
$(sz,t\bar z)$, while multiplication by $j$ sends it to $(-t,s)$,
which preserves the defining condition because
$\lambda\bar\lambda\equiv1\pmod2$.
We also have $I_1=(1+j)\R$, since the indicated multiple is
contained in $I_1$ and has the same index.
For the index calculation, view $\R$ as a lattice in $\C^2$ with
squared length $\N$.
Multiplicativity shows that left multiplication by a nonzero
$\alpha$ scales lengths by $\sqrt{\N(\alpha)}$ and hence
four-dimensional volumes by $\N(\alpha)^2$.

\begin{proposition}\label{twocount}
For every positive integer $n$, the two lattices give the representation
formula
\begin{equation}\label{two}
 4a(n)=
 \#\{A\in M_1:\N(A)=n\}
 -\#\{A\in M_2:\N(A)=2n\}.
\end{equation}
\end{proposition}
\begin{proof}
For a fixed norm of $s$, denote the numbers in the three nonzero
residue classes $1,\omega,\bar\omega$ by $A,B,B$, where conjugation
explains the equality of the last two counts.
Use $C,D,D$ for the corresponding counts at a fixed norm of $t$.
The contribution of this pair of norms to the square of
\eqref{single} is
\[
       (A-B)(C-D)=(AC+2BD)-(AD+BC+BD).
\]
The two parentheses on the right count pairs of nonzero residue
classes satisfying the conditions for $I_1$ and $I_\omega$,
respectively.
If either coordinate is zero modulo two, the other must also be
zero for either condition, and the counts cancel.
Summing over pairs of norms with total $2n$ and using
$I_1=(1+j)\R$ now gives \eqref{two}, since $\N(1+j)=2$.
\end{proof}

To identify this formula with the classical one, let $r_P(n)$ and
$r_Q(n)$ count integral representations by the forms
\begin{align*}
 P(a,b,c,d)&=a^2+ab+3b^2+c^2+cd+3d^2,\\
 Q(a,b,c,d)&=2(a^2+b^2+c^2+d^2)+2ac+ad+bc-2bd .
\end{align*}
Here $P$ is the norm on $M_1$, and $Q$ is half the norm on
$M_2$ in the coordinates
\[
                s=2a+c+d\omega,\qquad t=2b-d+c\omega .
\]
These coordinates automatically satisfy the condition
$t\equiv\omega\bar s\pmod2$ that defines the second lattice.
Conversely, for $s=A+B\omega$ and $t=C+D\omega$ the inverse
formulas $c=D$, $d=B$, $a=(A-D)/2$ and $b=(C+B)/2$ are integral
precisely under that congruence.
Expanding the norm gives $N(s)+N(t)=2Q(a,b,c,d)$, so we can write
\eqref{two} in the classical form $4a(n)=r_P(n)-r_Q(n)$.

Langlands \cite[pp.~1, 3, Theorem~4]{Langlands} states the
corresponding formula at primes $p\ne11$ for $C$ and two
isogenous curves, and points to page~901 of Hecke's
\emph{Mathematische Werke} as an antecedent.
Harder \cite[pp.~211, 215, 217--218]{Harder} attributes the
theta-series identity to Hecke, then explains the passage to the
point count for the model $y^2+y=x^3-x^2-10x-20$ by means of
Hecke correspondences and Eichler's congruence relation.
For an exposition with the model $C$ itself and the same forms
$P,Q$, see also Funke \cite[slides~10--16]{Funke}.
The calculation above identifies the forms and proves the series
identity without using that theory.

\subsection{Classification of the required lattices}
Let $\B=\Q\R$ be the rational span of the ring, in which every
nonzero $A$ has inverse $A^*/\N(A)$.
Consider full lattices in $\B$ stable under right multiplication
by $\R$, calling two lattices equivalent if one is obtained from
the other by left multiplication by a nonzero element of $\B$.
We shall distinguish these classes by studying finite quotients and
bounding a determinant in four dimensions.

\begin{lemma}\label{modules}
Every finite right $\R$-module has square order.
A simple right module of characteristic $p$ has $p^2$ elements,
and the number of maximal right ideals in $\R/p\R$ is $p+1$ for
$p\ne11$ and one for $p=11$.
\end{lemma}
\begin{proof}
Recall that a simple module is nonzero and has no proper nonzero
submodule.
In a finite simple module the subgroup killed by any prime divisor
$p$ of its order is nonzero and hence is the whole module.
Sending $1$ to any nonzero element thus realizes this module as
a quotient of $\R/p\R$ by a maximal right ideal.

For $p\ne11$, Lemma~\ref{split} identifies the proper nonzero
right ideals with matrices whose images lie in a fixed line of
$\F_p^2$.
Indeed, right multiplication by the matrix units isolates either
column and puts it in either position.
It follows that the allowed columns form a subspace and that every
matrix with both columns in that subspace belongs to the ideal.
There are $p+1$ lines, giving as many maximal right ideals, all
of index $p^2$.

At the exceptional prime $p=11$ we use the element $\varpi=2\omega-1$,
which satisfies $\varpi^2=-11$ and $j\varpi=-\varpi j$.
The ideal $J_0=\varpi\R/11\R$ is two-sided, has square zero and
has quotient $\F_{11}[j]/(j^2+1)$, a field of order $11^2$
since $-1$ is a nonsquare modulo eleven.
For a simple module $S$ the submodule $SJ_0$ must vanish, since
$SJ_0=S$ would imply $S=SJ_0^2=0$.
Thus every maximal right ideal contains $J_0$, proving uniqueness
and the claimed index in this case as well.
Induction on the order, taking a proper nonzero submodule and its
quotient when necessary, proves the assertion for every finite module.
\end{proof}

\begin{lemma}\label{classes}
The two lattices $M_1$ and $M_2$ represent all the equivalence
classes just defined, and they are inequivalent.
\end{lemma}
\begin{proof}
Choose a shortest nonzero vector $\alpha$ in the given lattice $M$
and put $L=\alpha^{-1}M$.
Then $L$ has minimum length one and contains $1$, hence also $\R$
by stability under right multiplication.
By Lemma~\ref{modules} the finite index $h=|L/\R|$ is a square.

Here a short projection argument gives enough information about $h$.
In any Euclidean lattice a shortest nonzero vector $e$ of length $r$
is primitive, so it extends to a basis by the Euclidean algorithm
on its coordinates.
Orthogonal projection onto $e^\perp$ sends the remaining basis
vectors to a basis of a lattice whose covolume is the original
covolume divided by $r$.
Every nonzero projected vector has a lift with component along $e$
of length at most $r/2$, since we can subtract the nearest integral
multiple of $e$ from any lift.
That lift has length at least $r$, so the projected vector has
length at least $r\sqrt{3}/2$.

Starting with $L$ and projecting in dimensions four, three and two,
we express its covolume as the product of the shortest lengths
in $L$ and in the three projected lattices.
Since a fundamental parallelogram for $\OO$ has area $\sqrt{11}/2$,
we obtain the bound
\[
  \frac{11}{4h}=\operatorname{covol}(L)
       \ \ge\ \prod_{i=0}^3(\sqrt{3}/2)^i
       =\frac{27}{64}.
\]
In particular, $h\le176/27<9$, so the only possible square indices
are one and four.
If the index is one, the lattice $L$ already equals $\R$.
If the index is four, $L/\R$ is simple by Lemma~\ref{modules} and
is killed by two, so $2L$ is a right ideal of index $16/4=4$
in $\R$ containing $2\R$.
By the same lemma the three distinct ideals $I_\lambda$ account for
every possibility, and they yield at most two classes because
$I_1=(1+j)\R$ and $jI_\omega=I_{\bar\omega}$.

Finally, if $I_\omega=\beta\R$, the index calculation would give
$\N(\beta)=2$ with $\beta\in I_\omega$.
The only elements of this norm in $\R$ are $\pm1\pm j$, none of
which satisfies the defining congruence for $I_\omega$.
This proves that the two classes are distinct.
\end{proof}

\section{The Euler product}\label{brandt}

For $r,s\in\{1,2\}$ let $B(n)_{rs}$ count sublattices of $M_r$
of index $n^2$ that are stable under right multiplication by $\R$
and belong to the class of $M_s$.
These are Brandt matrices with the source class indexing the row
\cite[Chapter~41]{Voight}.
We give the counting argument in detail, since it explains both
the factor at eleven and a second occurrence of the modulus five.

Changing the representative of a class changes none of these counts,
as left multiplication gives a bijection preserving relative indices.
The sublattices in the first class have the form $\alpha\R$, and
each has exactly four generators, since the units of $\R$ are the
norm-one elements $\pm1,\pm j$.
Whenever $\alpha\R\subseteq M_r$, comparison of the covolumes
within $\R$ gives the relative index
\[
             [M_r:\alpha\R]=\frac{\N(\alpha)^2}{[\R:M_r]} .
\]
Since $[\R:M_2]=4$, the two norm conditions in
Proposition~\ref{twocount} correspond to the same relative index
$n^2$ and give the formula
\begin{equation}\label{eigen}
                  a(n)=B(n)_{11}-B(n)_{21}.
\end{equation}

For every prime $p$, the right modules $M_r/pM_r$ and $\R/p\R$
are isomorphic.
For $M_2$ at odd primes this follows from its inclusion into $\R$
of index four, since the determinant of an inclusion matrix of
index prime to $p$ is invertible modulo $p$.
At two we instead use the inclusion
$\bar\omega(1+j)\R\subseteq M_2$.
The generator satisfies the defining congruence because
$\omega^2\equiv\bar\omega\pmod2$, and its norm is six, giving
index $6^2/4=9$ in $M_2$.

Every quotient of order $p^2$ is simple by Lemma~\ref{modules}
and is killed by $p$.
Thus the sublattices counted in each row of $B(p)$ are the inverse
images of the maximal right ideals of $\R/p\R$ under the preceding
identification.
The row sums consequently equal $p+1$ when $p\ne11$, and one
when $p=11$.

\begin{proposition}\label{chainsprop}
With $B(t)$ interpreted as the zero matrix for nonintegral $t$,
we have
\begin{equation}\label{chains}
             B(p)B(n)=B(pn)+\mathbf 1_{p\ne11}\,pB(n/p)
\end{equation}
for every prime $p$ and every positive integer $n$.
\end{proposition}
\begin{proof}
The $(r,s)$ entry on the left counts chains
$M_r\supseteq M'\supseteq L$ of successive indices $p^2,n^2$,
with all lattices stable under the right action and $L$ in class $s$.
Fix such a final lattice $L$ of index $(pn)^2$ in $M_r$.
Its image in $M_r/pM_r$ is proper, since the determinant of
the inclusion is divisible by $p$.
The number of choices of $M'$ is the number of maximal right
ideals containing this image.

If $p\ne11$, any nonzero proper image is itself a maximal right
ideal, so there is only one choice of intermediate lattice.
All $p+1$ ideals become available when the image vanishes,
or equivalently when $L\subseteq pM_r$.
Since $[M_r:pM_r]=p^4$, this requires $p\mid n$ and amounts to
writing $L=pL_0$ with $L_0$ of index $(n/p)^2$ in $M_r$ and in
the same class as $L$.
These lattices contribute the additional $pB(n/p)$ on the right.
For $p=11$ the unique maximal right ideal contains every proper
image, so each final lattice occurs just once.
\end{proof}

\begin{proof}[Proof of \eqref{rec} and \eqref{Eulerprod}]
The difference of the two rows of $B(p)$ has sum zero,
and its first entry is $a(p)$ by \eqref{eigen}.
Thus $(1,-1)$ is a left eigenvector of $B(p)$ with eigenvalue
$a(p)$, so multiplying \eqref{chains} on the left by this vector and
reading the first entry gives \eqref{rec} for every $p,n$.
For $(p,m)=1$, induction on $k$ in the recurrence gives
$a(p^km)=a(p^k)a(m)$, and at each prime the same recurrence gives
\[
 \sum_{k\ge0} a(p^k)T^k
        =\big(1-a(p)T+\mathbf1_{p\ne11}\,pT^2\big)^{-1}.
\]
Using \eqref{claim} and $a(11)=1$ in these local generating
functions proves the Euler product \eqref{Eulerprod}.

The same identity holds with absolute convergence for
$\sigma=\Re s>2$.
Indeed, the bound $|t_p|\le p$ shows that the sum of the absolute
values of all terms of positive degree in each local expansion
is at most $z_p/(1-z_p)$, where
$z_p=p^{1-\sigma}+p^{1-2\sigma}$.
Since $z_p<5/8$ and $\sum_p z_p$ converges in this range, the
local series may be multiplied absolutely.
\end{proof}

\subsection{A second source of the modulus five}
The first-column entries of $B(p)$ both lie between zero and the
common row sum, giving $|a(p)|\le p+1$ directly from \eqref{eigen}.
Moreover, there are four norm-two elements in $\R$, so $B(2)_{11}=1$.
Together with $a(2)=-2$ from the product and the row sums, this gives
\[
                 B(2)=\begin{pmatrix}1&2\\3&0\end{pmatrix}.
\]
The chain formula gives $B(p)B(2)=B(2p)=B(2)B(p)$ for $p\ne2$,
so $B(p)$ commutes with $B(2)$ for every prime $p$.
Comparing the upper left entries in the two matrix products gives
$3B(p)_{12}=2B(p)_{21}$.
Writing these off-diagonal entries as $2k$ and $3k$ and using the
first row sum in \eqref{eigen} therefore gives
\[
                 a(p)=p+1-5k\qquad(p\ne11).
\]
This argument uses neither the prime formula nor the product $h$,
and so supplies a second proof of the two assertions about
$a(p)$ in \eqref{three} that are independent of $t_p$.
Once the point-count formula is known, it identifies $k$ with
$\#C(\F_p)/5$.

\section{The normalized newform of level 11}\label{modularity}

The arithmetic work has identified the Dirichlet series of $C$,
and it remains to show directly that $f$ is the required newform.
The first step is to recover the inversion law for the square of the eta
function from Euler's pentagonal identity.
We then check the transformation of the product by following the
twelve cosets of $\Gamma_0(11)$, which also gives the expansions at
both cusps.
Finally, the recurrence \eqref{rec} gives the Hecke eigenvalues,
and an elementary maximum argument shows that the old space vanishes.

\subsection{Inversion from the pentagonal identity}
For $\tau$ in the upper half-plane $\mathfrak H$ we take
\[
 q=e^{2\pi i\tau},\qquad
 \eta(\tau)=e^{\pi i\tau/12}E(q),\qquad
 \phi(\tau)=\eta(\tau)^2,\qquad
 f(\tau)=\phi(\tau)\phi(11\tau).
\]
For $|q|\le r<1$ the product defining $E$ converges absolutely to a
nonzero value, since the sum of the absolute values of the terms
in $-\sum_{m,j\ge1}q^{mj}/j$ is bounded by $r/(1-r)^2$ and its
exponential is $E(q)$.
This absolutely convergent series in $q$ also shows that $\eta$,
$\phi$ and $f$ are analytic and that the formal expansion of
$F$ agrees with its convergent expansion.
For comparison with the following proof by Gaussian summation, see
Kong and Teo \cite{KT} for a derivation starting from Jacobi's
triple product.

\begin{lemma}\label{gauss}
For any real $x$ and positive real number $b$ we have
\begin{equation}\label{periodic}
 \sum_{n\in\Z}e^{-\pi b(n+x)^2}
  =\frac1{\sqrt b}\sum_{m\in\Z}e^{-\pi m^2/b}e^{2\pi imx}.
\end{equation}
\end{lemma}
\begin{proof}
Both series converge uniformly for $0\le x\le1$ by comparison
with Gaussian tails.
Integrating the left side against $e^{-2\pi imx}$ on the unit
interval gives $I(m)$, where for real $\xi$ we write
\[
 I(\xi)=\int_{-\infty}^{\infty}e^{-\pi bt^2}e^{-2\pi i\xi t}\,\dd t .
\]
Indeed, the substitutions $t=n+x$ join the intervals without
changing the exponential of integral frequency.
Differentiation in $\xi$ is justified by the integrable majorant
$2\pi|t|e^{-\pi bt^2}$, and integration by parts gives
$I'(\xi)=-(2\pi\xi/b)I(\xi)$.
Squaring the positive integral at zero and using polar coordinates
gives $I(0)^2=2\pi\int_0^\infty r e^{-\pi br^2}\,\dd r=1/b$.
Consequently $I(m)=b^{-1/2}e^{-\pi m^2/b}$, just as on the
right of \eqref{periodic}.

For completeness, let $D_0$ be the difference of the two continuous
periodic functions in \eqref{periodic}.
Its integral against every exponential of integral frequency
vanishes, so for each positive integer $M$ we have
\[
 \int_{-1/2}^{1/2}D_0(x-t)K_M(t)\,\dd t=0,\qquad
 K_M(t)=\frac1M\left|\sum_{j=0}^{M-1}e^{2\pi ijt}\right|^2 .
\]
Expanding the square shows that this nonnegative kernel has
integral one.
For $0<\delta\le |t|\le1/2$ the formula for the finite geometric
sum gives $K_M(t)\le 1/(M\sin^2(\pi\delta))$.
Subtracting $D_0(x)$ inside the integral and using uniform
continuity for $|t|<\delta$, we see that $|D_0(x)|$ is bounded by
the maximum oscillation over distances at most $\delta$ plus
$2\max|D_0|/(M\sin^2(\pi\delta))$.
Letting $M$ tend to infinity and then $\delta$ tend to zero
proves the lemma.
\end{proof}

Let $\chi$ have period twelve, taking the value one on $\pm1$,
minus one on $\pm5$ and zero on the remaining classes.
For the pentagonal numbers in \eqref{pentEuler} we have
$24P(r)+1=(6r-1)^2$ and $\chi(6r-1)=(-1)^r$.
Since exactly one of $n,-n$ is of the form $6r-1$ when $(n,6)=1$,
pairing opposite integers gives the classical theta expansion
(compare Rolen \cite[\S5]{Rolen})
\begin{equation}\label{eta12}
              \eta(\tau)=\frac12\sum_{n\in\Z}
                   \chi(n)e^{\pi i\tau n^2/12}.
\end{equation}
The finite sum that occurs on transforming \eqref{eta12} is
\[
 \sum_{r=0}^{11}\chi(r)e^{2\pi imr/12}
   =2\cos(\pi m/6)-2\cos(5\pi m/6)
   =\sqrt{12}\,\chi(m).
\]
Indeed, the second cosine is $(-1)^m$ times the first, and
for odd $m$ the first is $\sqrt{3}\,\chi(m)/2$.
For $y>0$ split \eqref{eta12} at $\tau=iy$ into the classes
$n=12j+r$ and use \eqref{periodic} with $b=12y$ and $x=r/12$.
The finite sum just evaluated then yields
\[
 \eta(iy)=\frac{1}{2\sqrt{12y}}\sum_{m\in\Z}e^{-\pi m^2/(12y)}
                \sqrt{12}\,\chi(m)=y^{-1/2}\eta(i/y).
\]
Squaring eliminates any choice of a complex square root, and
together with translation in the product this gives
\begin{equation}\label{etaST}
 \phi(-1/\tau)=-i\tau\phi(\tau),\qquad
 \phi(\tau+1)=\zeta\phi(\tau),\qquad \zeta=e^{2\pi i/12}.
\end{equation}
The first identity extends from the positive imaginary axis
to $\mathfrak H$ by uniqueness of power series.
Indeed, a first nonzero term in a local series makes a zero
isolated, so a difference vanishing on an interval vanishes in
a neighborhood and thence throughout the connected half-plane.

\subsection{The multiplier on the twelve cosets}
Write $G=\mathrm{SL}_2(\Z)$ and let $\Gamma=\Gamma_0(11)$ be
the subgroup in which the lower left entry is divisible by eleven.
For an integer $k$ and a function $g$ on $\mathfrak H$ define
\[
  (g|_k\gamma)(\tau)=(c\tau+d)^{-k}g\left(\frac{a\tau+b}{c\tau+d}\right),
       \qquad \gamma=\begin{pmatrix}a&b\\c&d\end{pmatrix}\in G .
\]
Substitution gives $(g|_k\gamma)|_k\beta=g|_k(\gamma\beta)$, so we
can evaluate this action by factoring a matrix into the generators
\[
             S=\begin{pmatrix}0&-1\\1&0\end{pmatrix},
       \qquad T=\begin{pmatrix}1&1\\0&1\end{pmatrix}.
\]
To see why these two matrices suffice, take $c\ne0$, set
$h=\lfloor a/c\rfloor$ and write
\begin{equation}\label{euclid}
 \gamma=T^h S\gamma_1,\qquad
 \gamma_1=\begin{pmatrix}c&d\\hc-a&hd-b\end{pmatrix}.
\end{equation}
As $|hc-a|<|c|$, this reduces any matrix to $\pm T^m$ for some
integer $m$, with the negative sign supplied by $S^2=-I$.

By \eqref{etaST} there is consequently a uniquely determined
exponent $\nu(\gamma)$ modulo twelve such that
\[
       \phi|_1\gamma=\zeta^{\nu(\gamma)}\phi,\qquad
       \nu(T)=1,\quad \nu(S)=-3 .
\]
Uniqueness follows from nonvanishing of $\phi$, and the composition
rule shows that $\nu$ is additive on products.
For $\gamma\in\Gamma$ the integer matrix
\[
         \gamma^\sharp=\begin{pmatrix}a&11b\\c/11&d\end{pmatrix}
\]
also lies in $G$, and the operation is conjugation by
$\operatorname{diag}(11,1)$.
Since $\gamma^\sharp(11\tau)=11\gamma(\tau)$ in the fractional
linear action, the two factors of $f$ give
\begin{equation}\label{pairmult}
           f|_2\gamma=\zeta^{\nu(\gamma)+\nu(\gamma^\sharp)}f.
\end{equation}

\begin{lemma}\label{cancelmult}
For every $\gamma\in\Gamma$ the sum of the two exponents
in \eqref{pairmult} is zero modulo twelve.
\end{lemma}
\begin{proof}
We claim that a complete set of representatives for the cosets
$\Gamma\backslash G$ is given by $R_\infty=I$ and $R_j=ST^j$
for $0\le j\le10$.
Indeed, two matrices $A,B$ give the same coset exactly when the
lower left entry of $AB^{-1}$ vanishes modulo eleven.
That entry is the determinant of their bottom rows, and these
rows are nonzero modulo eleven.
The chosen representatives supply the twelve lines spanned by
$(0,1)$ and $(1,j)$ in $\F_{11}^2$.

For each representative $R$ and each $V=S,T$, choose $R'$ with
$\Gamma RV=\Gamma R'$ and form $RV(R')^{-1}$.
These elements generate $\Gamma$, since a word in the generators
and their inverses can be followed from coset to coset, using
inverse elements for the reversed steps.
When the word belongs to $\Gamma$ the initial and final representatives
are both $I$, so the intervening representatives cancel in the
product.

For $V=T$ the only nonidentity elements obtained are $T$ and
$ST^{11}S^{-1}$, whose sharp images are $T^{11}$ and $STS^{-1}$.
In either case additivity gives the required sum of twelve.
For $V=S$ the transitions between $R_\infty$ and $R_0$ give $I$
and $-I$, with $\nu(-I)=6$.
For the other transitions let $k_j$ be the integer from one to
ten satisfying $jk_j\equiv-1\pmod{11}$.
The bottom row of $R_jS$ is $(j,-1)$, so the remaining elements are
\[
 A_j=ST^jS(ST^{k_j})^{-1}
      =\begin{pmatrix}-k_j&-1\\jk_j+1&j\end{pmatrix},
       \qquad 1\le j\le10 .
\]
The word gives $\nu(A_j)=j-3-k_j$, while \eqref{euclid} applied
to the sharp images gives the last row of the table
\begin{equation}\label{nutable}
\renewcommand{\arraystretch}{1.2}
 \begin{array}{c|rrrrrrrrrr}
 j                  &1&2&3&4&5&6&7&8&9&10\\\hline
 k_j                &10&5&7&8&2&9&3&4&6&1\\
 (jk_j+1)/11        &1&1&2&3&1&5&2&3&5&1\\
 \nu(A_j)           &0&6&5&5&0&6&1&1&0&6\\
 \nu(A_j^\sharp)    &0&6&7&7&0&6&11&11&0&6
 \end{array}.
\end{equation}
To check the last row, each step of \eqref{euclid} contributes
$h-3$ until the terminal $T^m$ or $-T^m$ contributes $m$ or
$m+6$, respectively.
For example, starting from the first column $(-7,2)^{\mathsf t}$
of $A_3^\sharp$, the successive quotients $-4,-2$ leave $-T$.
Adding the two contributions to the terminal exponent gives
$(-4-3)+(-2-3)+7\equiv7\pmod{12}$.
Every column therefore has the required cancellation, and
additivity extends it to the whole subgroup.
\end{proof}

\subsection{The expansions at the cusps}
A weight-two cusp form with trivial character on $\Gamma$ is
a holomorphic function $g$ on $\mathfrak H$ satisfying $g|_2\gamma=g$
for $\gamma\in\Gamma$ and the following condition at every cusp.
For each $A\in G$, the function $g|_2 A$ must have an expansion
at infinity in positive integral powers of $e^{2\pi i\tau/w}$,
where the width $w$ is the least positive integer satisfying
$\Gamma AT^w=\Gamma A$.
Here $A\infty=a/c$ when $c\ne0$, and every rational number
occurs in this way by B\'ezout's identity.
Two such points are equivalent under $\Gamma$ exactly when their
cosets lie in the same orbit of right translation by $T$, since
the stabilizer of $\infty$ in $G$ consists of $\pm T^m$ and
$-I$ belongs to $\Gamma$.

By Lemma~\ref{cancelmult} it suffices to check the twelve representatives.
Right translation by $T$ fixes the identity coset and cycles the
others, giving width one at $\infty$ and width eleven at $0$.
At infinity $f$ begins with $q$ by \eqref{prod}, and at zero the
inversion law gives
\begin{equation}\label{cuspzero}
 \begin{aligned}
 (f|_2 S)(\tau)
 &=\tau^{-2}\phi(-1/\tau)\phi(-11/\tau)
        =-\frac{1}{11} f(\tau/11),\\
 (f|_2 ST^j)(\tau)
 &=-\frac{1}{11}\sum_{n\ge1}a(n)e^{2\pi in(\tau+j)/11}.
 \end{aligned}
\end{equation}
Thus $f$ vanishes to order one at each cusp.

\subsection{Newness and the Hecke operators}
Since $11$ is prime, the old space in weight two is by definition
spanned by $g(\tau)$ and $g(11\tau)$ for weight-two cusp forms
$g$ on $G$.
We show that every such $g$ vanishes, so the entire cuspidal space
at level eleven is new.

For such a $g$ the quotient $B_0=g^6/\phi^{12}$ is analytic on
$\mathfrak H$ by nonvanishing of $\phi$, and \eqref{etaST} makes
it invariant under $S$ and $T$.
At infinity the vanishing of $g$ gives $g=O(q)$, and the identity
$\phi^{12}=qE(q)^{24}$ therefore implies $B_0=O(q^5)$.
Every point of $\mathfrak H$ can be moved by $G$ into
$|\Re\tau|\le1/2$, $|\tau|\ge1$.
Indeed, choose coprime integers $c,d$ minimizing $|c\tau+d|$,
which is possible because any fixed upper bound first bounds
$|c|\Im\tau$ and then bounds $|d|$.
Complete this bottom row to an element of $G$ by B\'ezout's identity.
The image has maximal imaginary part $\Im\tau/|c\tau+d|^2$ in its
orbit, and translation brings it into the stated strip.
Its modulus is at least one, since otherwise inversion would
increase its imaginary part.

If $B_0$ were nonzero, its modulus would attain a positive global
maximum in $\mathfrak H$, since it tends uniformly to zero at the
top of this region and the part below any fixed height is compact.
At a maximum, a first nonconstant term in the local power series
could be made to point in the direction of the constant term by
choosing the argument of the increment.
For sufficiently small increments that term would dominate the
remaining error and strictly increase the modulus.
Thus $B_0$ would be constant locally and hence everywhere,
contradicting its decay at infinity.
This proves the asserted vanishing at level one.

For trivial character at level eleven the weight-two Hecke
operator of index $n\ge1$ is given in the usual normalization
\cite[(3.4.2)]{DI} by
\[
 (\mathcal T_n g)(\tau)=
 \sum_{\substack{ud=n\\ u,d>0,\ 11\nmid u}}\frac{u}{d}
       \sum_{b=0}^{d-1}g\left(\frac{u\tau+b}{d}\right).
\]
For $g=f$ the inner sum kills all indices not divisible by $d$
and multiplies each surviving term by $d$.
The term of index $dj$ now contributes $u\,a(dj)q^{uj}$, so for
every $m\ge1$ we obtain
\begin{equation}\label{heckeindex}
 [q^m]\mathcal T_n f
   =\sum_{\substack{u\mid(m,n)\\11\nmid u}}u\,a(mn/u^2).
\end{equation}

\begin{proof}[Conclusion of the proof of Theorem~\ref{main}]
To evaluate \eqref{heckeindex}, fix a prime $p$ and put
$r=p\,\mathbf1_{p\ne11}$.
Writing $u_j=a(p^j)$, we use \eqref{rec} to express the local
generating function as $A(X)=\sum_{j\ge0}u_jX^j=(1-a(p)X+rX^2)^{-1}$.
Taking a divided difference of this series gives the identity
\[
 \sum_{i,j\ge0}u_{i+j}X^iY^j
   =\frac{XA(X)-YA(Y)}{X-Y}
   =(1-rXY)A(X)A(Y).
\]
On dividing by $1-rXY$ and comparing coefficients we obtain
\[
           u_i u_j=\sum_{\ell=0}^{\min(i,j)}r^\ell u_{i+j-2\ell},
\]
where only the term $\ell=0$ occurs for $p=11$.
Multiplication over the primes using the multiplicativity proved in
Section~\ref{brandt} shows that \eqref{heckeindex} is $a(m)a(n)$.
Thus $\mathcal T_n f=a(n)f$ for every $n$, including
$\mathcal T_{11}f=f$ at the bad prime.
The old space is zero, so this simultaneous eigenform lies in
the new subspace, and $a(1)=1$ supplies the normalization.
The equality $L(f,s)=L(C,s)$ from \eqref{Eulerprod} therefore
establishes modularity at the conductor of $C$.
\end{proof}

\section{Scope of the argument}\label{extension}

The step from a residue to an integer admits a useful general
formulation.
Suppose a differential identity and Lemma~\ref{transfer} give
$b(p)\equiv t_p\pmod p$ for an eta product and the trace of a cubic.
If an independent argument gives $b(p)\equiv t_p\pmod M$ with
$M\ge2$ coprime to $p$, then
\[
                |b(p)|<(M-1)p
        \quad\Longrightarrow\quad b(p)=t_p ,
\]
since $|t_p|\le p$ and the difference is divisible by $Mp$.
In particular, parity alone suffices whenever the coefficient
bound is strictly smaller than $p$.

We illustrate the criterion with the classical example of conductor
thirty-two described in the lectures of Zudilin
\cite[slides~8--9]{Zudilin}.
Andrew Granville had already carried the calculation for
$y^2=x^3-x$ through to the Euler product in his 2011
Montr\'eal lectures \cite[\S\S9.3, 10.6 and~15.11]{Granville}.
His equation~(10.3) gives precisely the weighted sum of two squares
that occurs below.
He determines the trace using a second moment of character sums
and a congruence modulo eight.

I developed the argument with two congruences independently of
Granville's notes, first at conductor eleven and then at conductor
thirty-two.
Here a differential on a quartic gives the trace of the cubic
modulo $p$, and parity determines the integer in the resulting range.
For a direct proof using character sums on the related curve
$y^2=x^3+4x$, see Lee \cite{Lee}.
We make no priority claim for this second example.

\begin{proposition}\label{level32}
Let $b(n)$ be the coefficients of the eta product
\[
 F_{32}(q)=\eta(4\tau)^2\eta(8\tau)^2
          =qE(q^4)^2E(q^8)^2=\sum_{n\ge1} b(n)q^n .
\]
Then for every prime $p$ we have the identity
\[
             b(p)=p-\#\{(X,Y)\in\F_p^2:Y^2=X^3-X\}.
\]
\end{proposition}

\begin{proof}
Taking $Q=q^8$ in Jacobi's identity \eqref{jac}, we form the
three series
\[
 \thickmuskip=3mu\relax
 A=qG(-1;Q)=\sum_{n\in\Z}q^{(2n+1)^2},\quad
 B=G(-q^4;Q)=\sum_{n\in\Z}q^{4n^2},\quad
 R=G(q^4;Q)=\sum_{n\in\Z}(-1)^nq^{4n^2}.
\]
The corresponding products give $ABR=2qE(Q)^3$ and
$R=E(q^4)^2/E(Q)$, where the first equality uses the cancellation
$\prod_{n\ge1}(1+Q^n)\prod_{n\ge1}(1-Q^{2n-1})=1$.
Splitting pairs of indices according to parity and taking their
half-sum and half-difference gives
\[
 B^2+R^2=2B(q^2)^2,\quad B^2-R^2=2A(q^2)^2,\quad
 A^2=2A(q^2)B(q^2).
\]
For the first two identities, $B^2+R^2$ selects indices of the
same parity and $B^2-R^2$ selects indices of opposite parity.
In the last identity the two odd integers being squared have
half-sum and half-difference of opposite parity.
Multiplying the first two identities therefore gives $B^4-R^4=A^4$.

To compute the logarithmic derivative of the local parameter
$t=A/B=2q+O(q^2)$, we observe that \eqref{shifts} gives $Z(-1)=0$ and
$Z(-q^4)=Z(1/(-q^4))-1=-Z(-q^4)-1$, so the two completed
squares in \eqref{moving} vanish.
The initial factor $q$ in $A$ cancels the remaining difference
of constants, and \eqref{add} with $z=-q^4$, $b=-1$ gives
\[
 D\log t=4\big(H(-q^4)-H(-1)\big)
        =\frac{4q^2E(Q)^6R^2}{A^2B^2}=R^4 .
\]
Since $\sqrt{1-t^4}=R^2/B^2$ with the prescribed constant term,
we obtain the differential identity
\[
              \frac{Dt}{2\sqrt{1-t^4}}
                  =\frac{ABR^2}{2}=F_{32}(q).
\]
For an odd prime $p$, we apply Lemma~\ref{transfer} with $c=2$ and
$g(T)=1-T^4$.
Writing $m=(p-1)/2$, we see by the binomial theorem that
the two coefficients
\[
          [T^{p-1}](1-T^4)^m,\qquad
          [X^{p-1}](X^3-X)^m
\]
vanish for odd $m$ and both equal $(-1)^{m/2}\binom{m}{m/2}$
for even $m$.
Thus $b(p)$ is congruent to the required trace modulo $p$.

The trace is even because each of the three distinct roots
$0,1,-1$ contributes one point, while every other abscissa
contributes zero or two.
On the product side, differentiating \eqref{jac} at $z=1$ and
pairing the terms indexed by $-k$ and $k+1$ gives
\[
 F_{32}(q)=R\,q E(Q)^3
   =\sum_{\substack{k\ge0\\j\in\Z}}(-1)^{k+j}(2k+1)
                                      q^{(2k+1)^2+4j^2}.
\]
Since no prime is a square, $j$ cannot vanish at a prime exponent,
and pairing the two signs of $j$ shows that $b(p)$ is even.
There is at most one representation $p=r^2+s^2$ with $r,s>0$,
$r$ odd and $s$ even.
Indeed, the ratios $r/s$ from two representations both square
to $-1$ modulo $p$ and can be made equal by changing the sign of
one even coordinate.
The determinant of the resulting two vectors is even, divisible by
$p$ and of absolute value at most $p$, hence zero.
Equality of lengths and positivity of the odd coordinates force
the vectors to coincide.
We conclude that $|b(p)|\le2\sqrt p<p$ for $p\ge5$, so the
criterion with $M=2$ proves equality.
At two and three both sides vanish by direct calculation.
\end{proof}

Martin and Ono \cite[Theorems~1 and~2]{MartinOno} give further
examples, including the eta products at levels fourteen and fifteen.
The transfer of a coefficient modulo $p$ is uniform once the
differential has been identified.
The remaining work is specific to each product, since a point
of small order on the curve suggests an auxiliary modulus but
leaves two questions open.
One needs both an independent congruence on the product side
and a size bound strong enough to lift that congruence.
At conductor eleven the relatively large modulus five allows a
four-dimensional count of order $p$, while at conductor thirty-two
the two-dimensional representation makes the stricter bound for
parity available.

\section*{Acknowledgment}
The author used OpenAI's ChatGPT to develop the argument, search the
literature, check the calculations, and prepare the manuscript.

\end{document}